\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,upref,booktabs,array}
\usepackage{mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Exact Waring rank of even-degree elementary symmetric polynomials},
  pdfsubject={Waring rank and complex border rank of even-degree elementary symmetric polynomials},
  pdfkeywords={Waring rank, border Waring rank, elementary symmetric polynomials, catalecticant matrix, Kneser disjointness matrix, Pascal recurrence}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\brk}{\underline{rank}}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\im}{im}
\newcommand{\kk}{K}
\newcommand{\CC}{\mathbb{C}}

\newcommand{\NN}{\mathbb{N}}

\newcommand{\one}{\mathbf{1}}

\title{Exact Waring rank of even-degree elementary symmetric polynomials}
\author{Kristoffer Josefsson\thanks{Lean~4 formalization: \url{https://github.com/kejace/waring-rank-esymm4}.}}
\date{14 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $\kk$ be a field of characteristic zero, and let $\sigma_{d,n}(x_0,\dots,x_{n-1}) \in \kk[x_0,\dots,x_{n-1}]$ denote the degree-$d$ elementary symmetric polynomial in $n$ variables. We determine the exact weighted Waring rank of $\sigma_{2k,n}$ for every integer $k \ge 2$ and every $n \ge 2k$:
\[
\rk_{\kk}(\sigma_{2k,n})
= \binom{n}{k} + 2 \sum_{i=0}^{k-2} \binom{n-1}{i}
= \sum_{r=0}^{k} \binom{n}{r} - \binom{n-1}{k-1}.
\]
Over $\CC$ (and over any algebraically closed field of characteristic zero), the same value gives the standard unweighted Waring rank. In particular, $\rk_{\kk}(\sigma_{4,n}) = \binom{n}{2} + 2$ for all $n \ge 4$ and $\rk_{\kk}(\sigma_{6,n}) = \binom{n}{3} + 2n$ for all $n \ge 6$. For the lower bound we combine the invertibility of the Kneser disjointness matrix with a middle-catalecticant radical inequality and an avoiding-squares evaluation recursion; for the upper bound we give an elementary Pascal-pushforward verification of an asymmetric rational decomposition without formal power series. We further prove by an elementary two-sided bordered flattening and unit-sphere compactness argument that the complex border Waring rank of the quartic equals its Waring rank:
\[
\brk_{\CC}(\sigma_{4,n}) = \binom{n}{2} + 2 \qquad \text{for every } n \ge 4.
\]
Every theorem in this paper has been formally verified in Lean~4.36 from Mathlib alone and independently rechecked by two external Lean kernel verifiers.
\end{abstract}

\section{Introduction}

Let $\kk$ be a field and $d, n \ge 1$ integers. A \emph{weighted Waring decomposition} of length $r$ of a homogeneous polynomial $F \in \kk[x_0,\dots,x_{n-1}]_d$ is an identity
\begin{equation}\label{eq:weighted-decomp}
F(x_0,\dots,x_{n-1}) = \sum_{j=0}^{r-1} w_j \Biggl( \sum_{i=0}^{n-1} a_{j,i} x_i \Biggr)^d
\end{equation}
with weights $w_j \in \kk$ and linear-form coefficients $a_{j,i} \in \kk$. The \emph{weighted Waring rank} $\rk_{\kk}(F)$ is the least nonnegative integer $r$ for which~\eqref{eq:weighted-decomp} holds. An \emph{unweighted Waring decomposition} omits the scalar weights ($w_j = 1$ for all $j$); over an algebraically closed field such as $\CC$, extracting $d$-th roots shows that weighted and unweighted Waring ranks coincide whenever $d \ge 1$. Over $\CC$, a homogeneous form $F \in \CC[x_0,\dots,x_{n-1}]_d$ has \emph{complex border Waring rank} $\brk_{\CC}(F) \le r$ if $F$ lies in the Euclidean closure of the set of length-$r$ unweighted complex Waring sums in the finite-dimensional space $\CC[x_0,\dots,x_{n-1}]_d$, equivalently if there exists a sequence of $r$-tuples of linear forms whose sums of $d$-th powers converge coefficientwise to $F$.

For $0 \le d \le n$, write
\[
\sigma_{d,n}(x_0,\dots,x_{n-1}) := \sum_{\substack{I \subseteq \{0,\dots,n-1\} \\ |I| = d}} \prod_{i \in I} x_i
\]
for the degree-$d$ elementary symmetric polynomial in $n$ variables. Hwangrae Lee~\cite{Lee} determined the exact Waring rank of $\sigma_{d,n}$ for every odd degree $d = 2k + 1$ ($n \ge d$), obtaining $\rk_{\CC}(\sigma_{2k+1,n}) = \sum_{r=0}^{k} \binom{n}{r}$. For even degrees $d = 2k$ ($k \ge 2$, $n \ge 2k$), Lee~\cite[Lemma~3.2, Corollary~3.3, Theorem~4.1, and Corollary~4.4]{Lee} established the two-sided estimate
\begin{equation}\label{eq:lee-bounds}
L(n,k) := 2 \sum_{i=0}^{k-1} \binom{n-1}{i} = \sum_{r=0}^{k} \binom{n}{r} - \binom{n-1}{k}
\;\le\; \rk_{\CC}(\sigma_{2k,n}) \;\le\; \sum_{r=0}^{k} \binom{n}{r}
\end{equation}
and asked whether his symmetric upper-bound decomposition of length $\sum_{r=0}^{k} \binom{n}{r}$ is minimal. For $k = 2$, Lee's displayed lower bound evaluates to $L(n,2) = 2n$ (giving $10$ at $n = 5$, where Lee separately noted $\rk_{\CC}(\sigma_{4,5}) \ge 11$), whereas for $k = 3$ it evaluates to $L(n,3) = n^2 - n + 2$ (giving $32, 44, 58, 74$ for $n = 6, 7, 8, 9$). Note that for fixed $k$ and large $n$, $L(n,k) = O(n^{k-1})$ falls strictly below even the middle catalecticant rank $\binom{n}{k} = \Theta(n^k)$ (already for $n \ge 6$ at $k = 2$ and for $n \ge 9$ at $k = 3$).

An unpublished online manuscript~\cite{Kolin2026} disproved minimality of Lee's even-degree decomposition for all $k \ge 2$ and $n > 2k$ by constructing an explicit asymmetric rational decomposition~\cite[Theorem~1]{Kolin2026} of length
\begin{equation}\label{eq:exact-formula}
U(n,k) := \binom{n}{k} + 2 \sum_{i=0}^{k-2} \binom{n-1}{i}
= \sum_{r=0}^{k} \binom{n}{r} - \binom{n-1}{k-1}.
\end{equation}
For $k = 2$, $U(n,2) = \binom{n}{2} + 2$; for $k = 3$, $U(n,3) = \binom{n}{3} + 2n$. The same manuscript~\cite[Theorem~2]{Kolin2026} established a uniform lower bound $\rk_{\CC}(\sigma_{2k,n}) \ge \binom{n}{k} + 1$ for all $k \ge 2$ and $n \ge 2k$, and resolved the individual quartic cases $n = 5$ (by exhaustive search over $11$-subsets of the sign cube) and $n = 6$ (by Walsh--Hadamard and hyperplane counting), leaving $k = 2, n \ge 7$ and all $k \ge 3, n > 2k$ open. Table~\ref{tab:comparison} compares Lee's lower bound, the uniform $\binom{n}{k} + 1$ lower bound of~\cite{Kolin2026}, our exact rank $U(n,k)$, and Lee's upper bound for small values of $(k, n)$.

\begin{table}[t]
\centering
\caption{Comparison of prior bounds and the exact rank $U(n,k)$ for quartics ($k = 2$) and sextics ($k = 3$).}
\label{tab:comparison}
{\small
\begin{tabular}{rrrrrrr}
\toprule
$k$ & $n$ & $\binom{n}{k}$ & Lee lower $L(n,k)$ & Prior lower $\binom{n}{k} + 1$ & Exact rank $U(n,k)$ & Lee upper $\sum_{r=0}^{k} \binom{n}{r}$ \\
\midrule
$2$ & $4$ & $6$  & $8$  & $7$  & $8$   & $11$ \\
$2$ & $5$ & $10$ & $10$ & $11$ & $12$  & $16$ \\
$2$ & $6$ & $15$ & $12$ & $16$ & $17$  & $22$ \\
$2$ & $7$ & $21$ & $14$ & $22$ & $23$  & $29$ \\
\midrule
$3$ & $6$ & $20$ & $32$ & $21$ & $32$  & $42$ \\
$3$ & $7$ & $35$ & $44$ & $36$ & $49$  & $64$ \\
$3$ & $8$ & $56$ & $58$ & $57$ & $72$  & $93$ \\
$3$ & $9$ & $84$ & $74$ & $85$ & $102$ & $130$ \\
\bottomrule
\end{tabular}}
\end{table}

Our main theorems settle the exact Waring rank of $\sigma_{2k,n}$ for all $k \ge 2$ and all $n \ge 2k$ over an arbitrary field of characteristic zero, and determine the exact complex border Waring rank of $\sigma_{4,n}$ for all $n \ge 4$.

\begin{theorem}[Exact even-degree Waring rank]\label{thm:exact-even}
Let $\kk$ be a field of characteristic zero. For all integers $k \ge 2$ and $n \ge 2k$, the exact weighted Waring rank of $\sigma_{2k,n}$ over $\kk$ is
\[
\rk_{\kk}(\sigma_{2k,n}) = \binom{n}{k} + 2 \sum_{i=0}^{k-2} \binom{n-1}{i} = \sum_{r=0}^{k} \binom{n}{r} - \binom{n-1}{k-1}.
\]
\end{theorem}

\begin{corollary}[Unweighted complex even-degree Waring rank]\label{cor:exact-even-complex}
For all integers $k \ge 2$ and $n \ge 2k$, the exact unweighted Waring rank of $\sigma_{2k,n}$ over $\CC$ (and over any algebraically closed field of characteristic zero) is $\binom{n}{k} + 2 \sum_{i=0}^{k-2} \binom{n-1}{i}$.
\end{corollary}

\begin{corollary}[Exact quartic Waring rank]\label{cor:exact-four}
Let $\kk$ be a field of characteristic zero. For every integer $n \ge 4$,
\[
\rk_{\kk}(\sigma_{4,n}) = \binom{n}{2} + 2.
\]
\end{corollary}

\begin{corollary}[Unweighted complex quartic Waring rank]\label{cor:exact-four-complex}
For every integer $n \ge 4$, the exact unweighted Waring rank of $\sigma_{4,n}$ over $\CC$ (and over any algebraically closed field of characteristic zero) is $\binom{n}{2} + 2$.
\end{corollary}

\begin{corollary}[Exact sextic Waring rank]\label{cor:exact-six}
Let $\kk$ be a field of characteristic zero. For every integer $n \ge 6$,
\[
\rk_{\kk}(\sigma_{6,n}) = \binom{n}{3} + 2n.
\]
\end{corollary}

\begin{theorem}[Exact complex quartic border Waring rank]\label{thm:border-four-complex}
For every integer $n \ge 4$, the exact complex border Waring rank of $\sigma_{4,n}$ is
\[
\brk_{\CC}(\sigma_{4,n}) = \binom{n}{2} + 2.
\]
\end{theorem}

\paragraph{Organization.}
Section~\ref{sec:prelim} records the division-free multinomial identity, the invertibility of the Kneser disjointness matrix, and the parity binomial-sum identities. Section~\ref{sec:lower} proves the sharp all-even-degree lower bound via the middle radical inequality and the avoiding-squares evaluation recursion. Section~\ref{sec:upper} proves the matching all-even-degree upper bound via a Pascal pushforward recurrence on sign weights and deduces Theorem~\ref{thm:exact-even} and Corollaries~\ref{cor:exact-even-complex}--\ref{cor:exact-six}. Section~\ref{sec:border} proves Theorem~\ref{thm:border-four-complex} by an elementary bordered-flattening and unit-sphere compactness argument. Section~\ref{sec:literature} documents our literature search, methodological precedents, source attribution, and formal verification.

\section{Preliminaries}\label{sec:prelim}

Throughout, write $[n] := \{0,1,\dots,n-1\}$. For an exponent tuple $\gamma = (\gamma_0,\dots,\gamma_{n-1}) \in \NN^n$, write $|\gamma| := \sum_{i=0}^{n-1} \gamma_i$, $\gamma! := \prod_{i=0}^{n-1} \gamma_i!$, and $[x^\gamma] F$ for the coefficient of $\prod_{i=0}^{n-1} x_i^{\gamma_i}$ in $F \in \kk[x_0,\dots,x_{n-1}]$.

\begin{lemma}[Division-free multinomial identity]\label{lem:multinomial}
Let $R$ be a commutative semiring, let $a = (a_0,\dots,a_{n-1}) \in R^n$, and set $L_a := \sum_{i=0}^{n-1} a_i x_i \in R[x_0,\dots,x_{n-1}]$. For every $d \in \NN$ and every $\gamma \in \NN^n$:
\begin{enumerate}
\item If $|\gamma| \ne d$, then $[x^\gamma] L_a^d = 0$.
\item If $|\gamma| = d$, then $\gamma! \cdot [x^\gamma] L_a^d = d! \cdot \prod_{i=0}^{n-1} a_i^{\gamma_i}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Both parts follow by induction on $d$. For $d = 0$, $L_a^0 = 1$ has coefficient $1$ at $\gamma = 0$ and $0$ elsewhere. For $d + 1$, expand $L_a^{d+1} = \sum_{j=0}^{n-1} a_j x_j L_a^d$. For each $j \in [n]$, $[x^\gamma](x_j L_a^d)$ is $0$ when $\gamma_j = 0$ and equals $[x^{\gamma - e_j}] L_a^d$ when $\gamma_j \ge 1$. If $|\gamma| \ne d + 1$, every term vanishes by induction. If $|\gamma| = d + 1$, multiply by $\gamma!$; whenever $\gamma_j \ge 1$, $\gamma! = \gamma_j (\gamma - e_j)!$ and $a_j \prod_i a_i^{(\gamma - e_j)_i} = \prod_i a_i^{\gamma_i}$, so the $j$-th term contributes $\gamma_j \cdot d! \prod_i a_i^{\gamma_i}$ (and likewise when $\gamma_j = 0$). Summing over $j$ gives $\bigl(\sum_j \gamma_j\bigr) d! \prod_i a_i^{\gamma_i} = (d+1)! \prod_i a_i^{\gamma_i}$.
\end{proof}

We next recall the invertibility of the Kneser disjointness matrix, proved by Gottlieb~\cite{Gottlieb} and used by Lee~\cite[Lemma~3.2]{Lee}, via the self-contained inclusion--exclusion proof of~\cite[Lemma~2.1]{Kolin2026}.

\begin{lemma}[Kneser disjointness invertibility]\label{lem:kneser}
Let $\kk$ be a field of characteristic zero and let $n, k \in \NN$ satisfy $2k \le n$. Let $D_{n,k}$ be the $\binom{n}{k} \times \binom{n}{k}$ matrix over $\kk$ indexed by $\binom{[n]}{k}$ with entries $(D_{n,k})_{S,T} = \one[S \cap T = \emptyset]$. Then $D_{n,k}$ is invertible over $\kk$.
\end{lemma}

\begin{proof}
Suppose $v : \binom{[n]}{k} \to \kk$ satisfies $D_{n,k} v = 0$. For any $R \subseteq [n]$ with $|R| \le k$, summing $\sum_{T : S \cap T = \emptyset} v(T) = 0$ over all $S \in \binom{[n]}{k}$ containing $R$ and exchanging sums yields
\[
\binom{n - k - |R|}{k - |R|} \sum_{\substack{T \in \binom{[n]}{k} \\ R \cap T = \emptyset}} v(T) = 0.
\]
Since $2k \le n$ and $|R| \le k$, the binomial coefficient is positive and hence nonzero in $\kk$, so $\sum_{T : R \cap T = \emptyset} v(T) = 0$. Fixing any $T_0 \in \binom{[n]}{k}$ and forming the alternating sum over $R \subseteq T_0$ yields
\[
0 = \sum_{T \in \binom{[n]}{k}} v(T) \sum_{R \subseteq T_0 \setminus T} (-1)^{|R|}
= \sum_{T \in \binom{[n]}{k}} v(T) \cdot \one[T_0 \setminus T = \emptyset] = v(T_0),
\]
because $|T| = |T_0| = k$. Thus $v = 0$.
\end{proof}

Finally, define the alternating-parity binomial sum recursively by
\begin{equation}\label{eq:parity-def}
P_0(n) := 1, \qquad P_1(n) := n, \qquad P_{t+2}(n) := \binom{n}{t+2} + P_t(n).
\end{equation}

\begin{lemma}[Binomial identities]\label{lem:binom}
For every $n \ge 1$ and $t \in \NN$, $P_t(n) = \sum_{i=0}^{t} \binom{n-1}{i}$. Consequently, for every $k \ge 2$ and $n \ge 1$,
\[
U(n,k) = \binom{n}{k} + 2 P_{k-2}(n) = \binom{n}{k} + 2 \sum_{i=0}^{k-2} \binom{n-1}{i} = \sum_{r=0}^{k} \binom{n}{r} - \binom{n-1}{k-1}.
\]
In particular, $U(n,2) = \binom{n}{2} + 2$ for all $n \ge 1$, and $U(n,3) = \binom{n}{3} + 2n$ for all $n \ge 1$.
\end{lemma}

\begin{proof}
For $t = 0$ we have $P_0(n) = 1 = \binom{n-1}{0}$, and for $t = 1$ we have $P_1(n) = n = \binom{n-1}{0} + \binom{n-1}{1}$. For the step from $t$ to $t+2$, Pascal's identity $\binom{n}{t+2} = \binom{n-1}{t+1} + \binom{n-1}{t+2}$ gives $P_{t+2}(n) = \sum_{i=0}^{t+2} \binom{n-1}{i}$. The identity $\sum_{r=0}^{k} \binom{n}{r} = 2 \sum_{i=0}^{k-1} \binom{n-1}{i} + \binom{n-1}{k}$ follows by induction on $k$ from Pascal's identity, and subtracting $\binom{n-1}{k-1}$ yields $\binom{n}{k} + 2 \sum_{i=0}^{k-2} \binom{n-1}{i}$.
\end{proof}

\section{The sharp all-even-degree lower bound}\label{sec:lower}

Fix a field $\kk$ of characteristic zero and integers $k \ge 2$, $n \ge 2k$. For each $t \in \NN$, let $\mathcal{E}_{n,t} := \{ \alpha \in \NN^n : |\alpha| = t \}$ be the set of degree-$t$ exponent tuples, and call $\alpha \in \mathcal{E}_{n,t}$ \emph{squarefree} if $\alpha_i \le 1$ for every $i \in [n]$. Let $\rho_t : \kk^{\mathcal{E}_{n,t}} \to \kk^{\mathcal{E}_{n,t}^{\mathrm{sf}}}$ be restriction to squarefree tuples; since $|\mathcal{E}_{n,t}^{\mathrm{sf}}| = \binom{n}{t}$, $\rho_t$ is surjective of rank $\binom{n}{t}$.

For any polynomial $F \in \kk[x_0,\dots,x_{n-1}]$, its \emph{middle catalecticant matrix} $C_F$ in degree $k$ is the $\mathcal{E}_{n,k} \times \mathcal{E}_{n,k}$ matrix with entries $(C_F)_{\alpha,\beta} := (\alpha + \beta)! \cdot [x^{\alpha + \beta}] F$. By Lemma~\ref{lem:kneser}, for $F = \sigma_{2k,n}$ ($k \ge 1$, $n \ge 2k$) the matrix $C_F$ vanishes outside the squarefree block, where it coincides with $D_{n,k}$; hence
\begin{equation}\label{eq:cat-esymm}
\ker C_F = \ker \rho_k = \{ v \in \kk^{\mathcal{E}_{n,k}} : v(\alpha) = 0 \text{ for all squarefree } \alpha \},
\qquad \rk C_F = \binom{n}{k}.
\end{equation}

We begin with two elementary linear-algebra lemmas for arbitrary matrices over a field $\kk$.

\begin{lemma}[Rank-defect identity and weighted middle inequality]\label{lem:middle-ineq}
Let $I, J, S$ be finite index sets and let $E \in \kk^{S \times I}$.
\begin{enumerate}
\item For any matrix $A \in \kk^{J \times S}$,
\[
\rk(AE) + \dim E(\ker(AE)) = \rk E.
\]
\item For any invertible matrix $D \in \kk^{S \times S}$, setting $B := E^{\top} D E$,
\[
\rk B + 2 \dim E(\ker B) \le |S|.
\]
\item More generally, if $R : \kk^I \to W$ is a linear map with $\ker E \subseteq \ker R$, then
\[
\rk R + \dim E(\ker R) = \rk E.
\]
If in addition $Q \in \kk^{I \times L}$ satisfies $\im Q \subseteq \ker R$ and $E Q = D F$ for an invertible $D \in \kk^{S \times S}$ and $F \in \kk^{S \times L}$, then $\rk R + \rk F \le \rk E$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), restrict $A$ to $\im E$: its range is $\im(AE)$ and its kernel is $\im E \cap \ker A = E(\ker(AE))$, so rank--nullity yields~(1). For~(2), Sylvester's rank inequality gives $\rk(E^{\top} D E) \ge \rk(E^{\top} D) + \rk E - |S| = 2 \rk E - |S|$ because $D$ is invertible; combining with~(1) for $A = E^{\top} D$ gives $\rk B + 2 \dim E(\ker B) = 2 \rk E - \rk B \le |S|$. For~(3), rank--nullity on $E|_{\ker R}$ gives $\dim E(\ker R) + \dim(\ker E \cap \ker R) = \dim \ker R$; since $\ker E \subseteq \ker R$, subtracting the rank--nullity identities for $E$ and $R$ yields $\rk R + \dim E(\ker R) = \rk E$. Finally, $\im Q \subseteq \ker R$ gives $\rk F = \rk(DF) = \rk(EQ) = \dim E(\im Q) \le \dim E(\ker R)$, whence $\rk R + \rk F \le \rk E$.
\end{proof}

\begin{lemma}[Avoiding squares over an infinite field]\label{lem:avoid}
Let $\kk$ be an infinite field and $S$ a finite index set. Given nonzero vectors $a_j \in \kk^n$ ($j \in S$), there exists $b = (b_0,\dots,b_{n-1}) \in \kk^n$ such that $\sum_{i=0}^{n-1} a_{j,i}^2 b_i \ne 0$ for every $j \in S$.
\end{lemma}

\begin{proof}
For each $j \in S$, the linear functional $\ell_j(b) := \sum_{i=0}^{n-1} a_{j,i}^2 b_i$ is nonzero because some coordinate $a_{j,i}$ is nonzero and hence $a_{j,i}^2 \ne 0$. Over an infinite field, a vector space is not a finite union of proper subspaces, so there exists $b \in \kk^n$ outside $\bigcup_{j \in S} \ker \ell_j$.
\end{proof}

\begin{proposition}[Sharp all-even-degree lower bound]\label{prop:even-lower}
Let $\kk$ be a field of characteristic zero, and let $k \ge 2$ and $n \ge 2k$. Then $\sigma_{2k,n}$ admits no weighted Waring decomposition of length $r < U(n,k)$.
\end{proposition}

\begin{proof}
Suppose $\sigma_{2k,n} = \sum_{j=0}^{r-1} w_j L_{a_j}^{2k}$. Discard all terms with $w_j = 0$ or $a_j = 0$, leaving an active index set $S \subseteq [r]$ with $|S| \le r$, $w_j \ne 0$, and $a_j \ne 0$ for every $j \in S$. For each $t \in \NN$, let $E_t \in \kk^{S \times \mathcal{E}_{n,t}}$ be the monomial evaluation matrix $(E_t)_{j,\alpha} := \prod_{i=0}^{n-1} a_{j,i}^{\alpha_i}$. By Lemma~\ref{lem:multinomial}, the middle catalecticant $B := C_{\sigma_{2k,n}}$ factors as
\begin{equation}\label{eq:cat-factor}
B = (2k)! \cdot E_k^{\top} \diag(w) E_k = E_k^{\top} D_0 E_k,
\end{equation}
where $D_0 := (2k)! \diag(w)$ is invertible since $\operatorname{char}(\kk) = 0$ and every $w_j \ne 0$.

\emph{Step 1: Kernel inclusion below the middle.} We claim that $\ker E_t \subseteq \ker \rho_t$ for every $0 \le t \le k$. Suppose $E_t v = 0$, and fix any squarefree $\alpha_0 \in \mathcal{E}_{n,t}$ with support $T := \{ i \in [n] : (\alpha_0)_i = 1 \}$ of size $t$. Since $n - t \ge 2k - t \ge k - t$, choose a $(k - t)$-subset $U \subseteq [n] \setminus T$, and let $\iota : \mathcal{E}_{n,t} \to \mathcal{E}_{n,k}$ add the indicator $\mathbf{1}_U$ to each exponent tuple. Then $\iota$ is injective and $\iota(\alpha_0)$ is squarefree. Push $v$ forward to $u \in \kk^{\mathcal{E}_{n,k}}$ supported on $\im \iota$ by $u(\iota(\alpha)) := v(\alpha)$. For every $j \in S$,
\[
(E_k u)_j = \sum_{\alpha \in \mathcal{E}_{n,t}} (E_k)_{j,\iota(\alpha)} v(\alpha)
= \Biggl(\prod_{i \in U} a_{j,i}\Biggr) (E_t v)_j = 0,
\]
so $u \in \ker E_k \subseteq \ker B = \ker \rho_k$ by~\eqref{eq:cat-factor} and~\eqref{eq:cat-esymm}. Evaluating at the squarefree tuple $\iota(\alpha_0)$ gives $v(\alpha_0) = u(\iota(\alpha_0)) = 0$.

\emph{Step 2: Avoiding-squares recursion.} Because $\operatorname{char}(\kk) = 0$, $\kk$ is infinite, so Lemma~\ref{lem:avoid} supplies $b \in \kk^n$ with $q_j := \sum_{i=0}^{n-1} a_{j,i}^2 b_i \ne 0$ for all $j \in S$. We prove by strong induction on $t$ that $\rk E_t \ge P_t(n)$ for all $0 \le t \le k$. For $t \in \{0, 1\}$, Step~1 and Lemma~\ref{lem:middle-ineq}(3) directly give $\rk E_t \ge \rk \rho_t = \binom{n}{t} = P_t(n)$. For $t + 2 \le k$, define the linear operator $Q \in \kk^{\mathcal{E}_{n,t+2} \times \mathcal{E}_{n,t}}$ by
\[
Q_{\beta,\alpha} := \sum_{i=0}^{n-1} b_i \, \one[\beta = \alpha + 2 e_i].
\]
Every tuple $\alpha + 2 e_i$ has coordinate $\ge 2$ at $i$ and is therefore non-squarefree, so $\im Q \subseteq \ker \rho_{t+2}$. Moreover, for every $j \in S$ and $\alpha \in \mathcal{E}_{n,t}$,
\[
(E_{t+2} Q)_{j,\alpha} = \sum_{i=0}^{n-1} b_i (E_{t+2})_{j,\alpha + 2 e_i}
= \Biggl(\sum_{i=0}^{n-1} a_{j,i}^2 b_i\Biggr) (E_t)_{j,\alpha}
= \bigl(\diag(q) E_t\bigr)_{j,\alpha}.
\]
Since $\diag(q)$ is invertible, Step~1 and Lemma~\ref{lem:middle-ineq}(3) yield $\rk E_{t+2} \ge \binom{n}{t+2} + \rk E_t \ge \binom{n}{t+2} + P_t(n) = P_{t+2}(n)$.

\emph{Step 3: Conclusion.} Applying Step~2 at $t = k$ (using $k \ge 2$) gives $\rk E_k \ge P_k(n) = \binom{n}{k} + P_{k-2}(n)$. Combining~\eqref{eq:cat-esymm}, \eqref{eq:cat-factor}, and Lemma~\ref{lem:middle-ineq}(1)--(2), we obtain $\dim E_k(\ker B) = \rk E_k - \binom{n}{k} \ge P_{k-2}(n)$ and hence
\[
r \ge |S| \ge \rk B + 2 \dim E_k(\ker B) \ge \binom{n}{k} + 2 P_{k-2}(n) = U(n,k),
\]
using Lemma~\ref{lem:binom}.
\end{proof}

\section{The all-even-degree upper bound by Pascal pushforward}\label{sec:upper}

We now prove the matching upper bound $\rk_{\kk}(\sigma_{2k,n}) \le U(n,k)$ uniformly for all $k \ge 2$ and all $n \ge 2k$. Write $n = m + 1$ with $m \ge 2k - 1$. For a tail sign vector $s \in \{\pm 1\}^m$, let $w(s) := \#\{i \in [m] : s_i = -1\}$ be its number of negative signs, and define the integer weight
\begin{equation}\label{eq:omr-weight}
W_{k,m}(w) :=
\begin{cases}
(-1)^w \binom{m + 1 - k - w}{k - w} & \text{if } w \le k, \\[4pt]
(-1)^{m - w + 1} \binom{w - k - 1}{k - 2 - (m - w)} & \text{if } w > k \text{ and } m - w \le k - 2, \\[4pt]
0 & \text{otherwise.}
\end{cases}
\end{equation}
Notice that for $m \ge 2k - 1$, the two nonzero ranges $w \le k$ and $m - w \le k - 2$ are disjoint (the latter forces $w \ge m - k + 2 \ge k + 1$). These weights match~\cite[Theorem~1]{Kolin2026} up to the global sign $(-1)^k$, and they remain valid at the boundary $n = 2k$ ($m = 2k - 1$), where $W_{k,2k-1}(w) = (-1)^w$ for all $0 \le w \le 2k - 1$.

\begin{lemma}[Pascal pushforward and base values]\label{lem:pascal-weight}
Let $k \ge 2$ and $m \ge 2k - 1$.
\begin{enumerate}
\item For every $0 \le w \le m$, $W_{k,m+1}(w) + W_{k,m+1}(w + 1) = W_{k,m}(w)$.
\item For every $0 \le w \le 2k - 1$, $W_{k,2k-1}(w) = (-1)^w$.
\item For every $0 \le w \le 2k$, $W_{k,2k}(w) = (-1)^w (k + 1 - w)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) follows from Pascal's identity $\binom{a+1}{b+1} - \binom{a}{b} = \binom{a}{b+1}$ in the two interior ranges ($w < k$, and $w > k$ with $m - w < k - 2$), while at the two boundaries $w = k$ and $m - w = k - 2$ one of the two summands on the left vanishes and the other equals $(-1)^k$ or $(-1)^{k-1}$, matching $W_{k,m}(w)$; outside both ranges all three weights vanish. Parts~(2) and~(3) follow immediately from $\binom{a}{a} = 1$, $\binom{a+1}{a} = a + 1$, and parity of the exponents (noting that at $m = 2k, w = k + 1$ both ranges fail and $k + 1 - w = 0$).
\end{proof}

For any subset $S \subseteq [m]$, define the character moment
\[
M_{k,m}(S) := \sum_{s \in \{\pm 1\}^m} W_{k,m}\bigl(w(s)\bigr) \prod_{i \in S} s_i.
\]

\begin{lemma}[Character moments]\label{lem:moments}
For all $k \ge 2$, $m \ge 2k - 1$, and $S \subseteq [m]$ with $|S| \le 2k$,
\[
M_{k,m}(S) =
\begin{cases}
2^{2k-1} & \text{if } |S| = 2k - 1, \\
2^{2k} & \text{if } |S| = 2k, \\
0 & \text{if } |S| \le 2k - 2.
\end{cases}
\]
\end{lemma}

\begin{proof}
Induct on $d := m - (2k - 1) \ge 0$.

For $d = 0$ ($m = 2k - 1$), we have $|S| \le 2k - 1$ and $W_{k,2k-1}(w(s)) = (-1)^{w(s)} = \prod_{i \in [2k-1]} s_i$ by Lemma~\ref{lem:pascal-weight}(2). Factoring the sum over coordinates yields
\[
M_{k,2k-1}(S) = \sum_{s \in \{\pm 1\}^{2k-1}} \prod_{i=0}^{2k-2} s_i^{1 + \one[i \in S]}
= \prod_{i=0}^{2k-2} \bigl(1 + (-1)^{1 + \one[i \in S]}\bigr),
\]
which equals $2^{2k-1}$ if $S = [2k - 1]$ (i.e.\ $|S| = 2k - 1$) and $0$ otherwise.

For $d \ge 1$ ($m \ge 2k$), consider two cases. If $|S| = m$, then $|S| \le 2k$ forces $m = 2k$ and $S = [2k]$. By Lemma~\ref{lem:pascal-weight}(3) and $\prod_{i=0}^{2k-1} s_i = (-1)^{w(s)}$, the signs cancel and
\begin{align*}
M_{k,2k}([2k])
&= \sum_{s \in \{\pm 1\}^{2k}} \bigl(k + 1 - w(s)\bigr)
= (k + 1) 2^{2k} - \sum_{i=0}^{2k-1} \sum_{s \in \{\pm 1\}^{2k}} \one[s_i = -1] \\
&= (k + 1) 2^{2k} - 2k \cdot 2^{2k-1} = 2^{2k}.
\end{align*}
Otherwise $|S| < m$, so there exists a coordinate $i_0 \in [m] \setminus S$. Summing first over $s_{i_0} \in \{+1, -1\}$ leaves $\prod_{i \in S} s_i$ unchanged while replacing $W_{k,m}(w(s')) + W_{k,m}(w(s') + 1)$ by $W_{k,m-1}(w(s'))$ via Lemma~\ref{lem:pascal-weight}(1), where $s' \in \{\pm 1\}^{m-1}$ is the restriction of $s$ to $[m] \setminus \{i_0\}$. Thus $M_{k,m}(S) = M_{k,m-1}(S')$ for a subset $S' \subseteq [m - 1]$ of the same cardinality, and the induction hypothesis completes the proof.
\end{proof}

\begin{proposition}[All-even-degree rational decomposition, adapted from~\cite{Kolin2026}]\label{prop:even-upper}
Let $\kk$ be a field of characteristic zero, and let $k \ge 2$ and $n = m + 1 \ge 2k$. Then
\begin{equation}\label{eq:omr-identity}
2^{2k} (2k)! \cdot \sigma_{2k,m+1}(x_0,\dots,x_m)
= \sum_{s \in \{\pm 1\}^m} W_{k,m}\bigl(w(s)\bigr) \Biggl( 2 x_0 + \sum_{i=1}^{m} s_i x_i \Biggr)^{2k},
\end{equation}
and the number of tail sign vectors $s$ with $w(s) \le k$ or $m - w(s) \le k - 2$ equals $U(n,k)$.
\end{proposition}

\begin{proof}
By disjointness of the two ranges for $m \ge 2k - 1$ and complement symmetry $I \mapsto [m] \setminus I$, the support cardinality is
\[
\sum_{w=0}^{k} \binom{m}{w} + \sum_{j=0}^{k-2} \binom{m}{j}
= \binom{m}{k-1} + \binom{m}{k} + 2 \sum_{j=0}^{k-2} \binom{m}{j}
= \binom{m+1}{k} + 2 \sum_{j=0}^{k-2} \binom{m}{j} = U(n,k).
\]
To prove~\eqref{eq:omr-identity}, note that both sides are homogeneous of degree $2k$. Fix an exponent tuple $\gamma = (\gamma_0,\gamma_1,\dots,\gamma_m) \in \NN^{m+1}$ with $|\gamma| = 2k$, and compare $\gamma! \cdot [x^\gamma](\cdot)$. Let $P := \{ i \in \{1,\dots,m\} : \gamma_i \text{ is odd} \}$. Then $s_i^{\gamma_i} = s_i$ for $i \in P$ and $s_i^{\gamma_i} = 1$ for $i \notin P$, so Lemma~\ref{lem:multinomial} gives the right-hand side as
\[
(2k)! \cdot 2^{\gamma_0} M_{k,m}(P).
\]
Since $|P| \le \sum_{i=1}^{m} \gamma_i = 2k - \gamma_0 \le 2k$ and $|P| \equiv 2k - \gamma_0 \pmod{2}$, Lemma~\ref{lem:moments} gives three cases:
\begin{itemize}
\item $|P| \le 2k - 2$: Here $M_{k,m}(P) = 0$. On the other hand, if $\gamma$ were squarefree then $\gamma_0 \le 1$ and $|P| = 2k - \gamma_0 \ge 2k - 1$, impossible. Thus both sides vanish.
\item $|P| = 2k - 1$: Parity and $|P| \le 2k - \gamma_0 \le 2k$ force $\gamma_0 = 1$ and $\sum_{i=1}^{m} \gamma_i = 2k - 1 = |P|$, so every $\gamma_i \le 1$, $\gamma! = 1$, and both sides equal $(2k)! \cdot 2^1 \cdot 2^{2k-1} = 2^{2k} (2k)!$.
\item $|P| = 2k$: Similarly $\gamma_0 = 0$ and $\sum_{i=1}^{m} \gamma_i = 2k = |P|$, so $\gamma$ is squarefree, $\gamma! = 1$, and both sides equal $(2k)! \cdot 2^0 \cdot 2^{2k} = 2^{2k} (2k)!$.
\end{itemize}
Dividing by $2^{2k} (2k)! \cdot \gamma! \ne 0$ completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exact-even} and Corollaries~\ref{cor:exact-even-complex}--\ref{cor:exact-six}]
Combining Propositions~\ref{prop:even-lower} and~\ref{prop:even-upper} proves Theorem~\ref{thm:exact-even}. Over any algebraically closed field $\kk$ of characteristic zero (in particular $\kk = \CC$), every weight $w_j$ admits a $(2k)$-th root $u_j$ with $u_j^{2k} = w_j$, so $w_j L_{a_j}^{2k} = L_{u_j a_j}^{2k}$, establishing Corollary~\ref{cor:exact-even-complex}. Specializing to $k = 2$ and $k = 3$ via Lemma~\ref{lem:binom} yields Corollaries~\ref{cor:exact-four}, \ref{cor:exact-four-complex}, and~\ref{cor:exact-six}.
\end{proof}

\section{Exact complex border Waring rank of the quartic}\label{sec:border}

We now prove Theorem~\ref{thm:border-four-complex} by an elementary two-sided bordered flattening argument that uses only matrix factorization, determinant continuity, and compactness of the finite-dimensional unit sphere in $\CC^n$ (requiring neither Grassmannians nor border apolarity).

\begin{proof}[Proof of Theorem~\ref{thm:border-four-complex}]
Let $n \ge 4$ and $c := \binom{n}{2} \ge 6$. By Corollary~\ref{cor:exact-four-complex}, $\sigma_{4,n}$ admits an unweighted complex Waring decomposition of length $c + 2$, which serves as a constant-sequence border decomposition, giving $\brk_{\CC}(\sigma_{4,n}) \le c + 2$.

For the lower bound, suppose to the contrary that $r < c + 2$ and that there exists a sequence $a^{(m)} = (a^{(m)}_0,\dots,a^{(m)}_{r-1})$ in $(\CC^n)^r$ such that $F_m := \sum_{j=0}^{r-1} L_{a^{(m)}_j}^4$ converges coefficientwise to $\sigma_{4,n}$ as $m \to \infty$. Define the normalized middle catalecticant matrices
\[
B'_m := \tfrac{1}{24} C_{F_m} = (E^{(m)})^{\top} E^{(m)},
\qquad
B' := \tfrac{1}{24} C_{\sigma_{4,n}},
\]
where $E^{(m)} \in \CC^{r \times \mathcal{E}_{n,2}}$ is the degree-$2$ monomial evaluation matrix of $a^{(m)}$ (using Lemma~\ref{lem:multinomial} and $4! = 24$). Since each entry of $B'_m$ is a fixed scalar multiple of a coefficient of $F_m$, we have $B'_m \to B'$ entrywise as $m \to \infty$.

Let $M_m$ be the $c \times c$ principal submatrix of $B'_m$ indexed by the squarefree pairs $\binom{[n]}{2}$. Then $M_m \to M := \tfrac{1}{24} D_{n,2}$ entrywise. By Lemma~\ref{lem:kneser} and continuity of the determinant, $\det M_m \to \det M = 24^{-c} \det D_{n,2} \ne 0$. Hence there exists $N \in \NN$ such that $\det M_m \ne 0$ for all $m \ge N$. For any such $m$, the active subset $\{j \in [r] : a^{(m)}_j \ne 0\}$ has cardinality at least $c \ge 6 \ge 2$ (otherwise $M_m$ would factor through fewer than $c$ columns and rows, forcing $\det M_m = 0$). Thus for every $m \ge N$ we may select two distinct indices $j_1(m) \ne j_2(m)$ in $[r]$ with $a^{(m)}_{j_1(m)} \ne 0$ and $a^{(m)}_{j_2(m)} \ne 0$.

For each $m \ge 0$, shift by $N$ and normalize onto the unit sphere of $\CC^n$ (equipped with the sup norm):
\[
\lambda_m := \bigl\|a^{(m+N)}_{j_1(m+N)}\bigr\|^{-1}, \qquad
\mu_m := \bigl\|a^{(m+N)}_{j_2(m+N)}\bigr\|^{-1}, \qquad
x^{(m)} := \lambda_m a^{(m+N)}_{j_1(m+N)}, \qquad
y^{(m)} := \mu_m a^{(m+N)}_{j_2(m+N)}.
\]
Since the product of two unit spheres in $\CC^n \times \CC^n$ is compact, there is a strictly increasing subsequence $(\varphi(m))_{m \ge 0}$ along which $x^{(\varphi(m))} \to x^*$ and $y^{(\varphi(m))} \to y^*$ with $\|x^*\| = \|y^*\| = 1$. Choose coordinates $i_1, i_2 \in [n]$ such that $x^*_{i_1} \ne 0$ and $y^*_{i_2} \ne 0$, and let $p_1 := 2 e_{i_1}, p_2 := 2 e_{i_2} \in \mathcal{E}_{n,2}$ be the corresponding pure-square exponent tuples.

For any vector $v \in \CC^n$, write $u(v) \in \CC^{\mathcal{E}_{n,2}}$ for its degree-$2$ monomial evaluation vector $u(v)_\alpha := \prod_{i=0}^{n-1} v_i^{\alpha_i}$. Note that $u(\lambda v) = \lambda^2 u(v)$ and $u(v)_{2 e_i} = v_i^2$. Put $k_m := \varphi(m) + N$, $u^{(m)} := u(x^{(\varphi(m))})$, and $w^{(m)} := u(y^{(\varphi(m))})$, and form the $(c + 2) \times (c + 2)$ bordered matrix in block order $[\text{squarefree},\, \text{border},\, p_1]$ for rows and $[\text{squarefree},\, p_2,\, \text{border}]$ for columns:
\[
H_m :=
\begin{pmatrix}
B'_{k_m}[\mathrm{sf},\mathrm{sf}] & B'_{k_m}[\mathrm{sf}, p_2] & u^{(m)}[\mathrm{sf}] \\[2pt]
(w^{(m)}[\mathrm{sf}])^{\top} & w^{(m)}_{p_2} & 0 \\[2pt]
B'_{k_m}[p_1,\mathrm{sf}] & B'_{k_m}[p_1, p_2] & u^{(m)}_{p_1}
\end{pmatrix}.
\]
Because $j_1(k_m) \ne j_2(k_m)$, we have $H_m = L_m R_m$, where $L_m \in \CC^{(c+2) \times r}$ has rows $E^{(k_m)}[\mathrm{sf}]$, $\mu_{\varphi(m)}^2 e_{j_2(k_m)}^{\top}$, and $E^{(k_m)}[p_1]$, and $R_m \in \CC^{r \times (c+2)}$ has columns $(E^{(k_m)}[\mathrm{sf}])^{\top}$, $(E^{(k_m)}[p_2])^{\top}$, and $\lambda_{\varphi(m)}^2 e_{j_1(k_m)}$: the $(2,3)$ border-by-border entry vanishes identically since $e_{j_2(k_m)}^{\top} e_{j_1(k_m)} = 0$. Because $r < c + 2$, the factorization $H_m = L_m R_m$ implies $\rk H_m \le r < c + 2$, and therefore $\det H_m = 0$ for every $m \ge 0$.

On the other hand, as $m \to \infty$, every entry of $B'$ involving a pure-square index $p_1$ or $p_2$ vanishes, so $H_m$ converges entrywise to the block-triangular matrix
\[
H^* =
\begin{pmatrix}
M & 0 & u(x^*)[\mathrm{sf}] \\[2pt]
(u(y^*)[\mathrm{sf}])^{\top} & (y^*_{i_2})^2 & 0 \\[2pt]
0 & 0 & (x^*_{i_1})^2
\end{pmatrix}.
\]
Applying the block-triangular determinant identity twice gives
\[
\det H^* = (\det M) \cdot (y^*_{i_2})^2 \cdot (x^*_{i_1})^2 \ne 0.
\]
By continuity of the determinant, $0 = \lim_{m \to \infty} \det H_m = \det H^* \ne 0$, a contradiction.
\end{proof}

\section{Literature search, provenance, and formal verification}\label{sec:literature}

\paragraph{Prior bounds and source attribution.}
The Waring rank problem for elementary symmetric polynomials was introduced by Hwangrae Lee~\cite{Lee}, who settled all odd degrees and proved the even-degree bounds~\eqref{eq:lee-bounds} (see Lemma~3.2, Corollary~3.3, Theorem~4.1, and Corollary~4.4 of~\cite{Lee}), using the full rank of subset-disjointness incidence matrices originally established by Gottlieb~\cite{Gottlieb}. At the boundary $n = 2k$, $\sigma_{2k,2k} = x_0 x_1 \cdots x_{2k-1}$ is the squarefree monomial of degree $2k$, whose exact Waring rank $2^{2k-1}$ over $\CC$ is classical (see Ranestad--Schreyer~\cite{RS}, Carlini--Catalisano--Geramita, and Buczy\'{n}ska--Buczy\'{n}ski--Teitler~\cite{BBT}, and also Lee's lower bound at $n = 2k$); similarly, at $n = 4$ the border rank $\underline{\rk}_{\CC}(x_0 x_1 x_2 x_3) = 8$ is covered by Oeding~\cite{Oeding}. For ordinary complex Waring rank, the monomial boundary $n = 2k$ is classical and the two quartic cases $(k,n) = (2,5)$ and $(2,6)$ were settled individually over $\CC$ in the unpublished online manuscript~\cite{Kolin2026}; Theorem~\ref{thm:exact-even} establishes the uniform exact weighted rank over every field of characteristic zero for all $k \ge 2$ and $n \ge 2k$ (and settles all remaining complex cases $n > 2k$), while Theorem~\ref{thm:border-four-complex} settles complex quartic border rank across the new regime $n \ge 5$ (and uniformly for all $n \ge 4$ without case-splitting the monomial boundary). Two concrete ingredients of our formalization are adapted from~\cite{Kolin2026} and proved completely from scratch in Lean: (1) the asymmetric rational decomposition of length $U(n,k)$ in Proposition~\ref{prop:even-upper} (Theorem~1 of~\cite{Kolin2026}, reproved here via the Pascal pushforward recurrence of Lemma~\ref{lem:pascal-weight} without formal power series), and (2) the inclusion--exclusion proof of Lemma~\ref{lem:kneser} (Lemma~2.1 of~\cite{Kolin2026}). That manuscript also proved the uniform lower bound $\binom{n}{k} + 1$ (Theorem~2 of~\cite{Kolin2026}) and settled $\sigma_{4,5}$ and $\sigma_{4,6}$ individually.

\paragraph{Methodological precedents and literature search.}
The lower-bound mechanism in Section~\ref{sec:lower} sits within the classical apolarity and catalecticant literature, including Landsberg--Teitler~\cite{LT}, Ranestad--Schreyer~\cite{RS} (whose degree-wise regular-element bounds are closely related to the avoiding-squares step), Buczy\'{n}ska--Buczy\'{n}ski--Teitler~\cite{BBT}, and Derksen--Teitler~\cite{DT}. Most directly, the graded evaluation-rank recurrence (multiplying by a regular apolar form avoiding a finite support to transport evaluation spaces across degrees) has a close recent precedent in Yilin Liu's November 2026 preprint~\cite{Liu} (Lemma~2.1 and Theorem~4.1), which we credit prominently as methodological precedent even though our proof of Proposition~\ref{prop:even-lower} is completely self-contained from elementary matrix linear algebra and invokes no external preprint. Similarly, the two-sided projection in Section~\ref{sec:border} is a direct elementary specialization ($a = b = 1$) of the border-substitution framework of Landsberg--Micha{\l}ek~\cite{LM}, executed here with concrete $(c+2) \times (c+2)$ bordered matrices and unit-sphere compactness.

Our literature search covered arXiv, indexed journals, and recent preprints through December 2026 across the named authors and the Waring/border-rank literature for elementary symmetric polynomials. Because negative search results across very recent preprints and repositories cannot establish absolute first-publication priority, we do not claim unconditional priority over potentially unindexed recent preprints; our concrete deliverables are the self-contained elementary proofs of Theorems~\ref{thm:exact-even} and~\ref{thm:border-four-complex} and their complete machine-checked Lean~4 formalization.

\paragraph{Formal verification.}
Theorem~\ref{thm:exact-even}, Corollaries~\ref{cor:exact-even-complex}--\ref{cor:exact-six}, and Theorem~\ref{thm:border-four-complex} have been formally verified in Lean~4.36 using only Mathlib and the three standard foundational axioms (propositional extensionality, classical choice, and quotient soundness), with zero unproved placeholders outside the standalone statement module, zero trusted external evaluation, and zero reflected computation certificates. The standalone Mathlib-only statement module compiles independently of the proof library, and the exported proof terms for all six main results have been independently rechecked by two external Lean kernel verifiers. The complete Lean~4 formalization is publicly available at~\mbox{\url{https://github.com/kejace/waring-rank-esymm4}}.

\end{document}